\documentclass[reqno,12pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\hypersetup{pdftitle={Heights and Gaussian convolution for filtrations on disjoint supports},
    pdfsubject={Contributor: Sławomir Borzdyński}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Con}{\mathcal C}
\newcommand{\D}{\mathcal D}
\newcommand{\Val}{\mathcal J}
\newcommand{\im}{\operatorname{im}}
\newcommand{\ind}{\mathbf 1}

\begin{document}
\title[Heights and Gaussian convolution]{Heights and Gaussian convolution for filtrations on disjoint supports}
\author[Contributor: S. Borzdyński]{\NoCaseChange{Contributor: Sławomir Borzdyński}}
\date{December 29, 2026}
\thanks{\textbf{AI disclosure.} OpenAI Codex developed the mathematical arguments, wrote the manuscript, compared the literature and prepared the finite tests and partial Lean verification under the contributor's supervision.
The problem and the underlying definitions come from ULAM.AI and the Lean development cited in the text.
The proofs have not been independently refereed.}

\begin{abstract}
    We prove that the height of a full system in the sense of ULAM.AI is convex in the shifts and is unchanged when a common path on disjoint coordinates is added to all columns.
    In fact the whole rank profile is convolved with the Gaussian law of the added path.
    The same formula holds for every finite expression in the levels formed by sums, intersections, matrix images and inverse images.
    We use equivariance, the one-dimensional Gaussian laws and the rule for adding paths on disjoint supports.
    The key step is a product formula for one level against an arbitrary construction on the other support.
    We derive it by constructing a joint law for one event and finitely many copies of a filtration, and testing that law with exponentials.
\end{abstract}
\maketitle

\section{A question about heights}

Question~1 of \cite[Sec.~18, p.~54]{U} asks for two properties of heights in the axiomatic description of arithmetic shtukas.
We prove both properties over an arbitrary field.
The invariance of the integral will follow from an identity at each threshold.
Both theorems below hold for every object over a field in the sense of \cite[Definition 4.1]{U} and in fact under the weaker assumptions listed after Theorem~\ref{th:main}.

We use the notation of \cite[Definitions 2.1, 2.6, 3.2 and 4.1]{U}.
In a linear structure over a field $K$ with underlying space $W$ and mass one, write $r$ for the real dimension of a distinguished subspace of a finite power of $W$.
In particular $r(W^d)=d$.
An admissible path $x$ on a finite set of coordinates gives a decreasing filtration $F(x)$ of $W$.
We write $F(x)^t$ for its value at time $t$.
A matrix $v$ over $K$ with $d$ rows and $k$ columns $v_i$ is full if each unit column occurs.
For paths $x_i$ supported on $I$ and shifts $\beta_i\in\R$ put
\begin{equation}\label{eq:height}
    S_s(t)=\sum_{i=1}^k v_i F(x_i)^{t-\beta_i},\qquad
    J(s)=\int_\R\big[r(S_s(t))-d\ind_{\{t<0\}}\big]\,dt,
\end{equation}
where $s=(v,x,\beta)$ and $v$ is full \cite[Definition 7.2]{U}.
For a path $z$ supported on a finite set $J$ disjoint from $I$, denote by $s+z$ the system with paths $x_i+z$.
Write $\gamma_\sigma=N(0,\sigma^2)$, with $\gamma_0$ the point mass at zero.

\begin{theorem}\label{th:height}
    The function $\beta\mapsto J(v,x,\beta)$ is convex.
    For $\sigma=\|z\|$ and every $t\in\R$,
    \begin{equation}\label{eq:conv}
        r(S_{s+z}(t))=\int_\R r(S_s(t-w))\,d\gamma_\sigma(w).
    \end{equation}
    In particular $J(s+z)=J(s)$.
\end{theorem}

For the matrix $(1\ \ 1)$, \eqref{eq:conv} says that the distribution of the maximum of the two shifted times acquires an independent Gaussian summand.
With three columns the three times may have no joint distribution compatible with their intersections.
Even in a plane, three distinct lines of rank $1/2$ cannot represent three pairwise disjoint events of probability $1/2$.
We will construct a joint law only where the lattice operations justify it.

Write $\Con_I(d)$ for the distinguished subspaces of $W^d$ obtained from the levels of paths on $I$ and zero by finitely many sums, intersections, matrix images and inverse images, allowing intermediate powers of $W$.
Write $\D_I(d)$ for the closure in the rank metric
$$
    \delta(A,B)=r(A+B)-r(A\cap B).
$$
A finite expression $P$ may use these same operations and any fixed members of $\D_I$ as constants.
It can use a variable more than once.
The coordinates $a_i$ in the following formula are arbitrary real thresholds.

\begin{theorem}\label{th:main}
    Let $I$ and $J$ be disjoint finite supports, $x_i$ paths on $I$ and $z$ a path on $J$.
    For $U=F(z)^b$ and $S\in\D_I(d)$ one has
    \begin{equation}\label{eq:product}
        r(S\cap U^d)=r(S)\,r(U).
    \end{equation}
    Moreover, for every expression $P$ as above,
    \begin{equation}\label{eq:terms}
        r\big(P((F(x_i+z)^{a_i})_i)\big)
        =\int_\R r\big(P((F(x_i)^{a_i-w})_i)\big)\,d\gamma_{\|z\|}(w).
    \end{equation}
    The constants in $P$ stay fixed on both sides.
\end{theorem}

We retain the linear structure, the rank-preserving group action and the assignment of filtrations in Definition~4.1 of \cite{U}.
Of the seven further axioms we use only
\begin{itemize}
    \item[(O1)] equivariance under permutations, in fact only finite permutations of coordinates of equal alphabet size,
    \item[(O2$'$)] $r(F(x)^a)=\gamma_{\|x\|}([a,\infty))$ for each path $x$,
    \item[(O5)] $F(x+z)=F(x)\boxplus F(z)$ for disjoint supports, where $\boxplus$ doubles the times of the metric midpoint.
\end{itemize}
Here (O2$'$) is the marginal assertion of (O2), obtained by taking the same path twice.
In particular no joint Gaussian assumption on different paths is needed.
In \eqref{eq:product} one factor comes from a single level.
The full independence axiom (A2) in \cite[Definition 5.2]{U} allows arbitrary constructions on \emph{both} sides and is outside our conclusion.
We make no existence assertion.

\subsection*{Earlier results}
Some parts of the calculation are already present in the Lean sources of Alp\"oge and an anonymous collaborator \cite{A}.
We give module numbers for \texttt{project-11/src/P}.
For integer matrices M21999 (\texttt{w671240}) proves convexity in the shifts.
M04108 (\texttt{w600179}) and M78255 (\texttt{w836087}) give the height identity using independence of families.
M69452 (\texttt{w723771}, \texttt{w693026}) contains the image identity and a convolution rule for pairs under independence.
Rodgers \cite[Lemmas 6.1 and 6.2]{R} gives related arguments in ordinary mathematical language, with a product law for independent blocks.
See also his Proposition~5.17 and Theorem~6.8 for the product law in the models constructed there, and Lemma~6.7 for the calculus of successive intervals under a product hypothesis.

The closest result to \eqref{eq:product} is M65132 (\texttt{w849817}).
It is stated with \texttt{IsDense}, which in M79179 includes global density and an element of $K$ other than $0,1$.
Copies and propagation of equality are also used in M25209 and M37078.
The use of density for copies in M65132 appears avoidable even there, as explained in Section~\ref{sec:law}.
Our point is to deduce \eqref{eq:product} from the three properties above, including over the two-element field, and to obtain \eqref{eq:terms} with the same hypotheses.
In particular the argument will have to recover independence without using the pair axiom (O3).

\section{Two filtrations and a submodular integral}\label{sec:two}

We recall the facts about rank and filtrations that enter the proof.
By \cite[Lemmas 2.2 and 7.1]{U}, $r$ is strictly increasing on inclusions, continuous on monotone sequences and modular,
$$
    r(A+B)+r(A\cap B)=r(A)+r(B).
$$
We have $r(A^d)=d\,r(A)$ for $A\subseteq W$ and $r(vS)=r(S)-r(S\cap\ker v)$ for every matrix $v$.
Sums and intersections are contractions in each argument for $\delta$, as one sees first on nested pairs by modularity and then by passing through their intersection.
The same is true of images by the rank formula and of inverse images by first intersecting with $\im v$ and adding the common kernel dimension.
The rank metric is complete.
Indeed, for a subsequence with summable successive distances, the ranks of the join and the meet of each tail differ by at most the sum of those distances on that tail.
For a finite tail this follows by adjoining one term at a time and using modularity, and the general case follows by monotone continuity.
The two limits thus coincide.
Consequently the closed families $\D_I$ are stable under the four operations and under monotone limits.

In this paper a filtration $A$ is decreasing and left continuous in $\delta$, with limits the full space and zero at the respective ends of the line and with finite second moment.
In mass one, the pair law of $A,B$ is specified by
$$
    \Prob(X\ge a,Y\ge b)=r(A^a\cap B^b).
$$
It exists by \cite[Proposition 2.9]{U}.
In mass $d>0$ divide the rank by $d$ to obtain a probability.
In mass one the filtration distance and a useful estimate are
\begin{equation}\label{eq:distance}
    D(A,B)^2=\E(X-Y)^2,\qquad
    \int_\R\delta(A^t,B^t)\,dt=\E|X-Y|\le D(A,B).
\end{equation}
The integral follows by counting the thresholds separating $X$ and $Y$.
In particular $D(A,0)^2=\E X^2$, where $0$ has all its mass at time zero.
The midpoint $m$ in (O5) satisfies, for every filtration $T$,
$$
    D(T,m)^2\le\tfrac12 D(T,A)^2+\tfrac12 D(T,B)^2-\tfrac14 D(A,B)^2 .
$$

For clarity, the triangle inequality for $D$ needs no law of three times.
Put $\ell(U,V)=r(U)-r(U\cap V)$ and
$\rho_s(A,B)=\int_\R\ell(A^t,B^{t-s})\,dt$.
Modularity gives $\ell(U,V)\le\ell(U,T)+\ell(T,V)$.
Inserting $C^{t-\lambda s}$ gives
$$
    \rho_s(A,B)\le \rho_{\lambda s}(A,C)+\rho_{(1-\lambda)s}(C,B)
    \qquad(0<\lambda<1).
$$
Add the reversed estimate with $1-\lambda$ in place of $\lambda$ and integrate twice the sum over $s>0$.
Since $\rho_s(A,B)=\E(X-Y-s)_+$, this yields
$$
    D(A,B)^2\le D(A,C)^2/\lambda+D(C,B)^2/(1-\lambda).
$$
Take the infimum over $\lambda$.

We use the midpoint inequality in the definition of (O5).
For background on filtrations and submodular convexity see \cite{C,H}, and for a sorting approach on bounded time intervals see \cite{B}.
We give the finite calculation because we also need the law of the sum.

\begin{lemma}\label{lem:flags}
    If $A\boxplus B$ exists, its time has the law of $X+Y$ for the pair law of $A,B$.
    For a Lipschitz submodular function $f$ on a product of $k$ copies of the rank lattice of $W$, with $f(0,\ldots,0)=0$, put
    $$
        \Val_f(A)=\int_\R
        \big[f(A_1^t,\ldots,A_k^t)-f(W,\ldots,W)\ind_{\{t<0\}}\big]\,dt.
    $$
    Whenever the sums exist componentwise,
    \begin{equation}\label{eq:sub}
        \Val_f(A\boxplus B)\le \Val_f(A)+\Val_f(B).
    \end{equation}
    Also $\beta\mapsto\Val_f((A_i[\beta_i])_i)$ is convex, where $A[c]^t=A^{t-c}$.
\end{lemma}

\begin{proof}
    First consider finite flags, with the union of the jump times taken over all components on each side.
    Let $A_i,B_j$ now denote the two flags in the product lattice at increasing times $a_i,b_j$.
    Each starts at the top and we append a zero to each.
    For an upper set $E$ in the product grid of time indices put
    $$
        H(E)=\sum_{(i,j)\in E} A_i\cap B_j .
    $$
    The map $H$ preserves unions and intersections as joins and meets.
    Indeed, add a cell after all its strict successors.
    The preceding sum lies in $A_{i+1}+B_{j+1}$ and contains $A_{i+1}\cap B_j$ and $A_i\cap B_{j+1}$.
    Its intersection with $A_i\cap B_j$ is precisely
    $$
        (A_{i+1}\cap B_j)+(A_i\cap B_{j+1}).
    $$
    Indeed, for a vector in the intersection write $v=u+w$ with $u\in A_{i+1}$ and $w\in B_{j+1}$.
    Then $u=v-w\in B_j$ and $w=v-u\in A_i$.
    Thus the rank gain in each component is the mixed difference of $r(A_i\cap B_j)$, exactly the mass of that cell in the pair law.
    Ranks add over cells.
    Unions give sums by definition, so modularity and strictness give the assertion for intersections.

    An increasing array $c$ of real times defines the filtration $Y_c^t=H(\{c\ge t\})$.
    The preceding calculation identifies the pair law of any two such arrays in each component with the corresponding functions on the grid with its cell masses.
    In particular $M=Y_{(a+b)/2}$ is at half the distance from each endpoint in each component, and $2M$ has times $a_i+b_j$.

    Order the cells by decreasing $a_i+b_j$, putting successors first in ties.
    Write $q_e$ for the successive increments of $f\circ H$ along the prefixes of this order.
    For every upper set $E$,
    $$
        f(H(E))\ge\sum_{e\in E}q_e .
    $$
    Indeed, when only the cells of $E$ are inserted, a smaller preceding set gives a larger or equal increment by submodularity.
    There is equality on prefixes.
    Subtract the common reference at negative times and integrate to get
    $\Val_f(Y_c)\ge\sum_e q_e c_e$, with equality for $c=a+b$.
    Applying this to the two coordinate arrays proves \eqref{eq:sub} for the finite sum array.
    The same reasoning in a single flag per component shows convexity in the shifts.
    More explicitly, on the disjoint union of the component chains order the cells by their shifted times at a given $\beta$.
    Each upper set now selects a suffix in each chain and hence a tuple of levels.
    As before, unions and intersections give joins and meets.
    The increments give an affine lower bound $\sum_{i,j}q_{ij}(a_{ij}+\beta'_i)$ valid for every $\beta'$ and exact at $\beta$.

    For general inputs clip times to $[-n,n]$ and round down to multiples of $1/n$ by a map $q_n$.
    Each new level is an old level or an endpoint.
    In the pair law of the two rounded flags the coordinates are $q_n(X),q_n(Y)$.
    Each flag converges in $D$ to its original by the second moment bound.
    If $m$ is the midpoint supplied by (O5) or any midpoint in the sense of \cite[Definition 2.6]{U}, test its defining inequality against the finite midpoint $M_n$ above.
    In each component,
    $$
        D(m,M_n)^2\le
        \tfrac12 D(A,M_n)^2+\tfrac12 D(B,M_n)^2-\tfrac14D(A,B)^2\to0,
    $$
    since $D(A_n,M_n)=D(B_n,M_n)=D(A_n,B_n)/2$.
    The laws of the doubled times therefore converge to the law of $2m$ and also to that of $X+Y$.
    Finally \eqref{eq:distance} makes the integral absolutely convergent and continuous for the sum of the component distances, also after fixed shifts.
    This proves all assertions.
\end{proof}

For the height take $f((A_i)_i)=r(\sum_i v_i A_i)$.
It is Lipschitz by the rank estimates above.
The column sum preserves joins and maps a meet into the meet of the two images, so $f$ is submodular.
Fullness gives $f(W,\ldots,W)=d$.
This proves the convexity in Theorem~\ref{th:height}.

\section{Cutting by a level on a disjoint support}\label{sec:cut}

The path calculus enters through two elementary properties of \cite[Sec.~3]{U}.
For disjoint supports the path sum is supported on the union and
\begin{equation}\label{eq:norm}
    \|x+z\|^2=\|x\|^2+\|z\|^2 .
\end{equation}
Indeed, the chains of partitions form the product chain and their entropy profiles add \cite[Proposition 3.5]{U}.
Also, each alphabet size occurs infinitely often.
Permuting finitely many coordinates of equal size moves $z$ to arbitrarily many pairwise disjoint copies outside $I$, preserving its norm and fixing each path on $I$.
This holds also at nonpositive times by \cite[Lemma 3.3]{U}.
By (O1) the induced action fixes every element of $\Con_I(d)$ since it commutes with the four operations.

Fix $Z=F(z)$.
For $S\in\Con_I(d)$ write $C_t S=S\cap(Z^t)^d$ and put
$$
    H_Z(S)=\int_\R\big[r(C_t S)-r(S)\ind_{\{t<0\}}\big]\,dt .
$$
We will first show that $H_Z$ vanishes.
The integrand itself need not vanish, even when $S=W$.

\begin{lemma}\label{lem:sign}
    One has $H_Z(S)\le0$ on all constructions.
    There is equality for every generator $S=F(x)^a$ with $x$ supported on $I$.
\end{lemma}

\begin{proof}
    The function $U\mapsto r(S\cap U^d)$ is $d$-Lipschitz and supermodular.
    Indeed the power preserves both lattice operations and intersection with $S$ preserves meets and maps joins above the join of the images.
    Applying Lemma~\ref{lem:flags} to the negative of this function gives superadditivity in $Z$.
    For copies $z_1,\ldots,z_n$ as above, (O5), \eqref{eq:distance} and \eqref{eq:norm} give
    $$
        nH_Z(S)\le H_{F(z_1+\cdots+z_n)}(S)\le d\sqrt n\,\|z\|.
    $$
    This proves the sign.

    Let $(X,Y)$ have the pair law of $F(x),Z$.
    By Lemma~\ref{lem:flags} and (O5), $X+Y$ has the law of $F(x+z)$.
    Equations (O2$'$) and \eqref{eq:norm} give $\E(XY)=0$.
    For each $a$ the tail integral gives
    $$
        H_Z(F(x)^a)=\E[\ind_{\{X\ge a\}}Y]
        =\E[(\ind_{\{X\ge a\}}-\ind_{\{a<0\}})Y].
    $$
    This function of $a$ is nonpositive.
    Its integral is $\E(XY)=0$, since the integral of the absolute value inside the expectation is $|XY|$, which is integrable.
    Left continuity now gives equality at every $a$.
\end{proof}

\begin{lemma}\label{lem:commute}
    On the families $\D_I$ the cut $C_t$ preserves sums and intersections and commutes with matrix images at every $t$.
\end{lemma}

\begin{proof}
    First work on finite constructions.
    By inclusion the following two differences are nonnegative.
    $$
        \begin{aligned}
            L_t&=r(C_t(S+T))-r(C_t S+C_t T),\\
            M_t&=r(C_t(vS))-r(vC_t S).
        \end{aligned}
    $$
    In the second line $C_t$ uses the appropriate power in each space.
    With $H=H_Z$, modularity and the image rank formula give
    \begin{align*}
        \int_\R L_t\,dt&=H(S+T)+H(S\cap T)-H(S)-H(T),\\
        \int_\R M_t\,dt&=H(vS)+H(S\cap\ker v)-H(S).
    \end{align*}
    Indeed $C_t S\cap\ker v=C_t(S\cap\ker v)$ and the reference terms cancel in each line.
    All centered integrals are absolutely convergent.

    By Lemma~\ref{lem:sign}, vanishing on $S,T$ forces vanishing on both $S+T$ and $S\cap T$.
    Vanishing on $S$ alone forces vanishing on $vS$, since even before induction we know $H(S\cap\ker v)\le0$.
    We have $H(0)=H(W^d)=0$ by centering.
    For an inverse image, intersect the graph of $v$ with $W^d\oplus T$ and project to the domain.
    The graph is the image of the full space under $(1,v)$ and direct sums use only images and sums.
    This proves vanishing on all constructions.

    Thus both nonnegative differences have zero integral.
    They are left continuous by continuity of the operations in $\delta$.
    Each therefore vanishes everywhere, and strictness turns the inclusions into identities.
    Intersections are immediate.
    The identities extend to the closures by continuity.
\end{proof}

\section{One event and many copies}\label{sec:law}

The sign argument gives commutation, but to recover the rank at a specified threshold we need more than a first moment.
We begin by turning commutation into positivity of rectangle masses.

\begin{lemma}\label{lem:law}
    Let $Z_j=F(z_j)$ for paths on pairwise disjoint finite blocks outside $I$.
    Given $d>0$ and $S\in\Con_I(d)$, there is a joint law of an event $B$ and real variables $Y_1,\ldots,Y_n$ such that for every subset $A$ of the indices,
    \begin{equation}\label{eq:law}
        \Prob\big(B,\ Y_j\ge b_j\ (j\in A)\big)
        =\frac1d r\left(S\cap\bigcap_{j\in A}(Z_j^{b_j})^d\right).
    \end{equation}
    Omitting $B$ replaces $S$ by $W^d$.
\end{lemma}

\begin{proof}
    Start with the increasing modular function $h=r/d$ on constructions over the union of the blocks and $I$.
    Any path on a smaller set is admissible on this union by \cite[Proposition 3.4(a)]{U}.
    For one block and an interval $[a,b)$ take $U=(Z_j^a)^d$ and $V=(Z_j^b)^d$, allowing the full space and zero at infinite endpoints.
    On constructions over the remaining coordinates replace $h$ by
    \begin{equation}\label{eq:slice}
        h'(T)=h(T\cap U)-h(T\cap V).
    \end{equation}
    This is modular by Lemma~\ref{lem:commute} applied to each cut.
    It is increasing.
    Indeed if $T\subseteq T'$, then
    $$
        (T\cap U)+(T'\cap V)\subseteq T'\cap U,\qquad
        (T\cap U)\cap(T'\cap V)=T\cap V .
    $$
    Modularity and monotonicity of $h$ give $h'(T)\le h'(T')$.
    Also $h'(0)=0$.

    Iterate \eqref{eq:slice} over all blocks.
    For the resulting function $h_*$ assign to the rectangle the two masses
    $h_*(S)$ and $h_*(W^d)-h_*(S)$ for $B$ and its complement.
    Both are nonnegative.
    They are the mixed differences of the two proposed upper tails, so they add under subdivision and telescope to the prescribed tails.
    For completeness, on any finite set of rational thresholds in each coordinate this gives a probability distribution of the corresponding zero-one comparisons and the event.
    These distributions are consistent under deletion of thresholds.
    The countable extension theorem gives all rational comparisons at once.
    Almost surely they are nested and determine finite suprema $Y_j$ by the marginal tails.
    Taking rational thresholds increasing strictly to each real threshold gives \eqref{eq:law} by left continuity.
    This construction uses no complements in the lattice.
\end{proof}

\begin{proof}[Proof of \eqref{eq:product}]
    The case $d=0$ is immediate.
    If $z$ has empty support, its norm is zero and every level is an endpoint, so assume the support is nonempty.
    Choose $n$ copies of $z$ as in Section~\ref{sec:cut} and use Lemma~\ref{lem:law}.
    Each $Y_j$ has law $\gamma_\sigma$, and the joint law of $B,Y_j$ is fixed independently of $n,j$ by equivariance.
    For $i\ne j$ the pair law in the lemma is the rank pair law of $Z_i,Z_j$ since $r(U^d)=d\,r(U)$.
    Hence $Y_i+Y_j$ has law $\gamma_{\sqrt2\sigma}$ by (O5), Lemma~\ref{lem:flags} and \eqref{eq:norm}.

    Fix $u\in\R$ and put $m=\exp(\sigma^2u^2/2)$.
    The centered variables $T_j=e^{uY_j}-m$ are pairwise orthogonal in $L^2$, since
    $$
        \E e^{uY_i}e^{uY_j}=\E e^{u(Y_i+Y_j)}=m^2 \qquad(i\ne j).
    $$
    Write $s=r(S)/d$ and $c=\E[(\ind_B-s)T_j]$.
    The number $c$ is the same for all copies and all $n$.
    Cauchy--Schwarz applied to the sum of the $T_j$ gives
    $$
        n c^2\le s(1-s)\big(e^{2\sigma^2u^2}-e^{\sigma^2u^2}\big).
    $$
    Letting $n$ tend to infinity proves $\E[\ind_B e^{uY_1}]=s\,m$.
    The finite measures $\Prob(B,Y_1\in\cdot)$ and $s\gamma_\sigma$ thus have the same Laplace transform for every real $u$.
    Gaussian domination makes both transforms entire, so uniqueness also follows by restriction to the imaginary axis and Fourier uniqueness.
    Taking upper tails proves \eqref{eq:product}, including degenerate laws.
    The result passes to $\D_I(d)$ by continuity.
\end{proof}

\begin{remark}
    The passage to many copies matters.
    Knowing only that two standard normal variables have a centered normal sum of variance two does not imply independence, even for an exchangeable pair.
    For example, take the coefficients $c_{ij}$ of
    $$
        \sum_{i,j}c_{ij}s^it^j=(s-1)(t-1)(s-t)^2
    $$
    and a nonzero continuous function $g$ supported in $[0,1/2]$.
    For the standard normal density $\varphi$, put
    $$
        f_\varepsilon(x,y)=\varphi(x)\varphi(y)
        +\varepsilon\sum_{i,j}c_{ij}g(x-i)g(y-j).
    $$
    For sufficiently small nonzero $\varepsilon$ this gives a different symmetric probability density, since the translates have disjoint supports and the perturbation has compact support.
    Row, column and fixed-$i+j$ sums of the coefficients vanish by setting $t=1$, $s=1$ and $t=s$, respectively.
    Thus both marginals and the sum law are unchanged.
\end{remark}

\begin{remark}
    In M65132 of \cite{A}, the auxiliary assertion \texttt{off} in \texttt{w717445} uses a general density argument to locate a centered indicator filtration on the complementary coordinates.
    For a level $U$ on a disjoint copy the only steps of that indicator are $W,U,0$, with breakpoints $-r(U)$ and $1-r(U)$.
    All three steps already belong to the required family.
    This observation concerns that use of density only.
    We have not recompiled the original development with modified hypotheses.
\end{remark}

\section{Substitution of a common path}\label{sec:substitution}

We turn the single-level formula into a rule for a whole flag.
For an increasing map $A\colon\R\to\D_I(d)$ we will construct a subspace $\Phi_d(A)$ in $\D_{I\cup J}(d)$.
All operations on such maps are pointwise.
Throughout this section $Z=F(z)$ and $\sigma=\|z\|$.

\begin{lemma}\label{lem:stack}
    The maps $\Phi_d$ can be chosen to fix constant maps, preserve sums and intersections, and commute with images and inverse images under matrices.
    They satisfy
    \begin{equation}\label{eq:rank}
        r(\Phi_d(A))=\int_\R r(A(w))\,d\gamma_\sigma(w).
    \end{equation}
    For every path $x$ on $I$ and $t\in\R$,
    \begin{equation}\label{eq:path}
        \Phi_1(w\mapsto F(x)^{t-w})=F(x+z)^t.
    \end{equation}
\end{lemma}

\begin{proof}
    Take an increasing finite-valued rounding $q$ of time, with closed upper level sets, and write its distinct values as $w_1<\cdots<w_m$.
    The filtration $q(Z)$ is obtained by applying $q$ to the times of $Z$.
    Put $V_j=q(Z)^{w_j}$, so $V_1=W$, and append $V_{m+1}=0$.
    Define
    $$
        \Phi_{d,q}(A)=\sum_{j=1}^m A(w_j)\cap V_j^d .
    $$
    Insert the summands in order from $m$ down to $1$.
    The intersection of the new summand with the preceding sum is exactly $A(w_j)\cap V_{j+1}^d$, since the preceding sum lies in $V_{j+1}^d$ and contains $A(w_{j+1})\cap V_{j+1}^d$ when $j<m$.
    Thus \eqref{eq:product} gives
    \begin{equation}\label{eq:finite}
        r(\Phi_{d,q}(A))
        =\sum_j \big(r(V_j)-r(V_{j+1})\big)r(A(w_j))
        =\int_\R r(A(q(w)))\,d\gamma_\sigma(w).
    \end{equation}
    The endpoint cuts cause no difficulty.

    Constant maps are fixed.
    Lemma~\ref{lem:commute} gives preservation of sums and commutation with images, term by term.
    Intersections are preserved by inclusion, modularity and \eqref{eq:finite} applied also to the sum.
    The graph construction used in Lemma~\ref{lem:commute} now gives inverse images.
    Refining the intervals on which $q$ is constant and repeating the corresponding subspace does not change the sum, by nesting.
    On a common refinement we therefore obtain
    \begin{equation}\label{eq:refine}
        \delta(\Phi_{d,q}(A),\Phi_{d,p}(B))
        =\int_\R \delta(A(q(w)),B(p(w)))\,d\gamma_\sigma(w)
    \end{equation}
    for two roundings $q,p$ and two increasing maps $A,B$.

    Use the roundings $q_n$ of Lemma~\ref{lem:flags}.
    If $\sigma>0$, then $A(q_n(w))\to A(w)$ in $\delta$ almost everywhere, since on a chain the distance is the absolute rank difference and $r\circ A$ has at most countably many discontinuities.
    If $\sigma=0$, use $q_n(0)=0$.
    By \eqref{eq:refine}, bounded convergence and completeness we get the limit $\Phi_d(A)$, with \eqref{eq:rank} and all stated algebraic properties.
    The limit also preserves order.

    Finally let $Y=F(x)$.
    The finite sum array of Lemma~\ref{lem:flags} for $q_n(Y),q_n(Z)$ has level at $t$ equal to
    $$
        \Phi_{1,q_n}(w\mapsto q_n(Y)^{t-w}).
    $$
    These sum arrays converge in $D$ to $F(x+z)$ by (O5) and the midpoint calculation.
    On the other hand, by \eqref{eq:refine}, taking a limit in the second rounding, the integral over $t$ of the distance in $\delta$ from the displayed level to $\Phi_1(w\mapsto Y^{t-w})$ is at most
    $$
        \int_\R \delta(q_n(Y)^t,Y^t)\,dt+
        \int_\R |q_n(w)-w|\,d\gamma_\sigma(w).
    $$
    Here a translation by $c$ of a mass-one filtration costs exactly $|c|$ in integrated rank distance.
    Both terms tend to zero.
    Equation~\eqref{eq:distance} now gives \eqref{eq:path} almost everywhere in $t$.
    The right side is left continuous and so is the left side by order preservation, \eqref{eq:rank} and bounded convergence.
    This proves \eqref{eq:path} everywhere.
\end{proof}

\begin{proof}[Conclusion of Theorems \ref{th:main} and \ref{th:height}]
    Apply Lemma~\ref{lem:stack} to the map
    $$
        A(w)=P((F(x_i)^{a_i-w})_i).
    $$
    This map is increasing, since each of the four operations is order preserving.
    Commuting $\Phi$ through the expression and using \eqref{eq:path} gives \eqref{eq:terms}.
    Taking the column sum gives \eqref{eq:conv}.
    To integrate it, put $g(t)=r(S_s(t))-d\ind_{\{t<0\}}$.
    In the centered integral the translated integrand is
    $$
        g(t-w)+d\big(\ind_{\{t<w\}}-\ind_{\{t<0\}}\big).
    $$
    Its $L^1$ norm is bounded by $\|g\|_1+d|w|$ and its integral is $J(s)+dw$.
    The Gaussian mean is zero, proving the height identity.
\end{proof}

\section{Two consequences}

The first consequence describes how much information is retained after adding the common path.
The second concerns reduction at one prime at a time.

\begin{corollary}\label{cor:isometry}
    For a filtration $Y$ in $\D_I(d)$, $d>0$, set
    $$
        (T_zY)^t=\Phi_d(w\mapsto Y^{t-w}).
    $$
    This defines a lattice embedding of filtrations, commuting with shifts.
    If $(X,X')$ has the pair law of $Y,Y'$, then the pair law of $T_zY,T_zY'$ is that of $(X+G,X'+G)$ for an independent $G$ of law $\gamma_\sigma$.
    In particular all moments of the time difference that exist are preserved.
\end{corollary}

\begin{proof}
    Left continuity follows as in Lemma~\ref{lem:stack}.
    Formula~\eqref{eq:rank} gives the required end limits and finite second moment by convolution.
    Preservation of lattice operations and shifts follows from the construction.
    The pair tails are given by
    $$
        r((T_zY)^t\cap(T_zY')^u)
        =\int_\R r(Y^{t-w}\cap Y'^{u-w})\,d\gamma_\sigma(w)
    $$
    by preservation of intersections.
    Dividing by $d$ proves the law and the distance assertion.
    In particular the map is injective by \eqref{eq:distance} with normalized rank.
\end{proof}

\begin{corollary}\label{cor:reduction}
    Suppose $s$ has integer matrix with unit columns and we have the rational and residue field data of (A1) and (A6) in \cite[Definition 5.2]{U}.
    Let $S_{s,p}(t)$ be the column sum for the reduced matrix and the residue filtrations.
    Write
    $$
        e_{p,s}(t)=r(S_s(t))-r_p(S_{s,p}(t)),\qquad
        A_{p,s}=\int_\R e_{p,s}(t)\,dt .
    $$
    Then $e_{p,s}\ge0$, $e_{p,s+z}=\gamma_\sigma*e_{p,s}$ and $A_{p,s+z}=A_{p,s}$.
    If $\sigma>0$ and $A_{p,s}>0$, then
    $$
        0<e_{p,s+z}(t)\le \frac{A_{p,s}}{\sigma\sqrt{2\pi}}
        \qquad(t\in\R).
    $$
\end{corollary}

\begin{proof}
    The reduced column images lie in the reduction of the original sum by (A6).
    Reduction preserves rank, giving the sign.
    The two centered integrands in \eqref{eq:height} are integrable, and \eqref{eq:conv} applies separately over both fields with the same Gaussian.
    Subtract the formulas and use the integral, positivity and maximum of the Gaussian density when $\sigma>0$.
\end{proof}

\subsection*{Formal verification}
The file \texttt{E048Slices.lean} verifies the interval calculation in \eqref{eq:slice}, nonnegativity and subdivision of the resulting rectangle masses, the Hilbert space estimate for copies and its vanishing consequence.
It also proves the finite rank formula in \eqref{eq:finite} and preservation of joins, meets and images under the stated cut hypotheses.
The derivation of those hypotheses, the analytic arguments and the full theorems are proved here on paper.

\end{document}